\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\usepackage{xcolor}
\newtheorem*{thA}{Theorem A (uniform calibration law)}
\newtheorem*{thB}{Theorem B (recovery threshold)}
\newtheorem*{thC}{Theorem C (sharp separation)}

\newtheorem{lemma}{Lemma}
\newcommand{\dist}{\operatorname{dist}}
\title{Recovering maxima from calibration risk curves\\near a moving minimum}
\author{Atsuo Sadahiro}
\date{Version 1 \quad 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A calibration device has a persistent input offset and a separate bounded displacement on each call. How much does the first command matter when the response minimum moves with an unknown phase? For a constant limiting minimizer we derive a uniform small-error formula for every admissible first command. Committing the remaining design after two replies preserves the leading minimax risk. A quadratic family shows that the speed of the minimum enters the uniform remainder at sharp order. The limiting curve is a maximum of weighted translates of an explicit kernel. For three calls and an offset bound twice the individual bound, two peaks of this kernel recover the entire set of maximizing locations on an interval of length less than four in units of individual error. At length four even the family of all adaptive limiting curves can fail to identify this set. We compute the exact distance between competing curves near the threshold under power margins for widths from 3.94 to 4 and prescribed separations up to one half. The smaller of a width term and a local margin term gives the separation for both one condition and all conditions together. At width four, midpoint differentiability restores identification but does not guarantee uniform stability, even for weights induced by infinitely differentiable responses. A common first-order remainder bound at the midpoint gives positive separation.
\end{abstract}
\section{What a first command reveals}
Two inputs on opposite sides of a fold can have the same first sample reading. The second reading resolves this ambiguity at a known phase. Calibration must therefore control how much phase uncertainty can mimic a change of input. Near a stationary calibration input, a displacement of order $r$ produces a response error of order $r^2$. If that stationary input itself moves by order $r$, the placement of the first command survives in the leading constant.

Earlier work \cite{p2,p3} treats calibration at a fold and the timing of commitment. In particular, the two-reply conclusion for a fixed response and a moving quadratic example with linear drift at error ratio one are antecedents of the present analysis. Here we retain the first command as an argument, allow the conversion factor to vary with phase, and study which features of this variation the resulting curves determine. An optimized scalar risk alone does not supply these curves. A separate companion draft \cite{p5} treats three calls with a moving limiting minimum and a finite command constraint.

\paragraph{Relation to previous work.}
Pronzato and Walter \cite{pw} design experiments by the volume of a bounded-error consistency set. Our criterion is the worst radius after projecting to one sample coordinate. The response functions are known, with a shared displacement across calls. Our inverse data are entire limiting risk profiles obtained by varying the first command.

Dilation and erosion form a classical adjoint pair \cite{hr}. For positive weights, taking logarithms converts our maximum of products into a supremum of sums. The largest compatible weight below a prescribed data bound is an instance of residuation, as in the weighted-lattice framework of Maragos \cite{mar}. Akian, Gaubert and Kolokoltsov \cite{agk} analyze existence and uniqueness of entire functional preimages by coverings. We ask for a particular feature, the full set of maximizing locations, even if the rest of the weight is unidentified. The two-shift test below is an erosion of a peak set. Its elementary width bound alone does not address whether another calibration condition reveals a hidden maximum.

The use of observation distance in optimal recovery has a long history \cite{don}. Singh, Scott and Nowak \cite{ssn} relate density deviations to boundary distance in Hausdorff estimation of level sets from samples. Our data are nonlinear transforms with deterministic uniform error. Theorem C compares one such transform with the whole calibration family by constructing a single pair that attains both separation bounds. The realization and the boundary instability are part of this comparison.

\section{Experiment and forward law}
The input and phase range over nondegenerate compact intervals $I$ and $H$. The two exact sample readings are $f(s),g_r(s,\theta)$. Before observing them, a deterministic rule makes $m\ge3$ calls, each returning $g_r(a_i+w+e_i,\theta)$ with one shared $|w|\le c$ and arbitrary $|e_i|\le r$. Commands have clearance $c+r$ from the input endpoints. Put $\rho_r=c/r\to\rho\in(0,\infty)$. Design and inference use the known functions. After the calls, the sample readings are revealed and the rule estimates $s$. Risk is the supremum of absolute error over $s,\theta,w,(e_i)$, minimized by taking the midpoint of the extreme compatible samples for each record and then taking the infimum over designs. Commitment after $j$ replies means fixing all remaining commands jointly at that time. No regularity of the policy is assumed.

Specifically, $f$ has one nondegenerate interior fold $s_0$, is strictly monotone on either side and has no other stationary point. Both functions are $C^2$ on neighborhoods, and $g_r\to g_0$ in $C^2$. The responses at each phase separate sample inputs with a common positive lower Lipschitz bound in the maximum norm, i.e.,
$\max(|f(s)-f(y)|,|g_r(s,\theta)-g_r(y,\theta)|)\ge\ell |s-y|$ for some $\ell>0$. The phase derivative has absolute value at least $\beta>0$. For the limit and each model the sole stationary input $b_r(\theta)$ is a uniformly interior nondegenerate minimum, with $b_0$ constant. Fixed anchors are available strictly to either side of the entire minimum range. Then $\|b'_r\|_\infty=o(1)$ by implicit differentiation. Write
\[
 G_r=g_r(b_r,\theta),\quad \gamma_r=g_{r,ss}(b_r,\theta)/2,\qquad
 C_r(\theta)=\frac{|g_{r,\theta}(s_0,\theta)|\gamma_r(\theta)}
 {2|g_{r,s}(s_0,\theta)|\,|G'_r(\theta)|}.
\]
We suppress $r$ when unambiguous. All relevant denominators are bounded away from zero. Let $\omega(t)$ be the supremum of the oscillation of $g_{r,ss}$ over pairs at distance at most $t$ in the rectangle, over the sequence of models under consideration. It tends to zero. One may instead use the actual modulus for each $r$, with the same uniform bounds. Define
\[
 \eta_r=r+|\rho_r-\rho|+\|b'_r\|_\infty+\omega(r).
\]

\begin{thA} Fix $m,\rho$. Let $M_{r,j}(a)$ be the minimax absolute sample error with first command fixed at $a$, for unrestricted adaptation or commitment immediately after two replies. Then
\[
 \sup_{a\ {\rm admissible}}\left|
 \frac{M_{r,j}(a)}{r^2}-
 \max_{\theta\in H} C_r(\theta)K\!\left(\frac{a-b_r(\theta)}r\right)
 \right|=O(\eta_r),\qquad K=(1+X_{m,\rho})^2. \tag{1}
\]
The same statement holds for commitment after one reply with $X$ replaced by $Y$ when $\rho\le m-1$. No boundedness of the rescaled range of $b_r$ is required in (1). The use of the actual $C_r,b_r$ is important. Constants may depend on fixed $m,\rho$ and the common model bounds.

\end{thA}
Appendix~A, Section~\ref{speed}, shows why the speed term matters. Section 3 defines the radii and proves the game value. Appendix A completes the proof of Theorem A, including first commands whose scaled distances diverge.

Suppose further that the second input derivatives are uniformly Lipschitz in both variables, $\|g_r-g_0\|_{C^2}+|\rho_r-\rho|=O(r)$ and $b_r=d_r+rB+O(r^2)$ uniformly for a scalar $d_r$ and a continuous profile $B$. To see the rate for the moving minimum, note that $b_r-b_0=O(r)$ by uniform nondegeneracy and $C^2$ convergence at this rate. The mixed derivative $g_{0,s\theta}$ is Lipschitz in $s$: integrate $g_{0,ss}$ between two inputs, difference the integral in phase and use the uniform Lipschitz bound in phase before passing to the limit. Since $g_{0,s\theta}(b_0,\theta)=0$, implicit differentiation gives $\|b'_r\|_\infty=O(r)$. Consequently $\eta_r=O(r)$ and $C_r=C_0+O(r)$. Write $C=C_0$. Thus (1) gives a uniform $O(r^3)$ remainder in the sample error with $F(z)=\max_\theta C(\theta)K(z-B(\theta))$ at $z=(a-d_r)/r$. Taking infima gives the same free-command risk $r^2\inf_z F(z)+O(r^3)$ for full adaptation and commitment after two replies. Indeed $K$ is nondecreasing on $[\rho,\infty)$ and even, so an optimizing $z$ exists in $[\min B-\rho,\max B+\rho]$, eventually admissible. The result does not assert an exact equality at positive $r$.
\section{An explicit kernel}
Put $n=m-1$, $k=m-2$, $R=\min(1/k,\rho/n)$. For $0<x<R$ define
\begin{align*}
 a&=\rho-x,\quad h=\rho-kx,\quad Q=(1+x)^2,\quad
 D=nx+\frac{(nx-1)_+^2}{2(2-kx)},\\
 J_x(d)&=1-d+\sqrt{(1+d-kx)^2-Q}\quad(d\ge nx),\\
 P(x)&=\begin{cases}
 2D-a& D\le a+h,\\
 h+\tfrac12\left(kx-s+\dfrac{Q}{2-kx-s}\right),\quad s=-J_x(a+h)&D>a+h .
 \end{cases}
\end{align*}
Here $a$ is a local endpoint, unrelated to physical command notation. With reversed intervals interpreted as empty, set
\begin{align*}
 F_j(x)&=[\rho-(2(m-j)-1)x,-\rho+(2j+1)x],\\
 E_x&=\bigcup_{j=1}^{m-2}F_j(x)\ \cup\ \{p:a\le |p|\le P(x)\},\\
 X(p)&=\inf\big(\{0<x<R:p\in E_x\}\cup\{R\}\big),\\
 Y(p)&=\min\left\{\rho/n,\min_{0\le j<m}
 \max\left(\frac{\rho+p}{2j+1},\frac{\rho-p}{2(m-j)-1}\right)\right\}.
\end{align*}
The dependence on $m,\rho$ is implicit. Both radii are even. For $\rho\le1$ we have $D=nx$ and $P=(2m-1)x-\rho$, so $X=Y$.

\paragraph{Geometry of the endpoints.}
Write $J=J_x$. It is strictly increasing and concave, from $1-nx>-x$ to the limiting value $2-kx$. For $p\ge a$ consider
\[
 d=a+z,\qquad e=p-z,\qquad |z|\le h.
\]
There exists a choice with $d,e>nx$ and $J(d)+J(e)>0$ exactly when $p>P(x)$. Indeed both the smaller distance and the sum of the two $J$ values are maximized at $z=\min((p-a)/2,h)$ by balancing. In the balanced case the common distance must exceed $D$, as follows by squaring the test $J(d)>0$ when $d>1$. In the constrained case $a+h>nx$. If $D\le a+h$ the test holds for $p>a+2h$. Otherwise solve $J(p-h)>-J(a+h)$ using
$J^{-1}(s)=(kx-s+Q/(2-kx-s))/2$.
The two formulas agree at the transition. Dropping the constraint gives
$P\ge2D-a\ge(2n+1)x-\rho$ (in the second branch this also follows by concavity at the root).

The intervals expand at speed at least one at each end. Only the second branch of $P$ needs checking. In
$J_x(2\rho-nx)+J_x(p-h)$ move $p$ at speed one with $x$. With $U=1+2\rho-(2k+1)x$ the derivative of the first term is
\[
 n-\frac{(2k+1)U+1+x}{\sqrt{U^2-Q}}<-k.
\]
For the second term $p-h$ has speed $1+k$ and $1+p-h-kx=1+p-\rho$ has speed one. Its derivative along this path is
\[
 -1-k+\frac{p-\rho-x}{\sqrt{(1+p-\rho)^2-Q}}<-k
\]
since $p-h>nx$ gives $p-\rho>x$. The sum decreases and is strictly increasing in $p$ at fixed $x$, so the root moves faster than one. Thus $E_x=\{X\le x\}$ for $0<x<R$ by continuity, and $X$ is 1-Lipschitz by expanding a sublevel interval until the cap. The formula for $Y$ gives the same Lipschitz bound. Both are nondecreasing on $[\rho,\infty)$.

\subsection{The height game}
At command $y$ a reply can be any element of
\[
 Z+B_v(y,t),\qquad B_v(y,t)=[(|y-t|-v)_+^2,(|y-t|+v)^2].
\]
The unknown height $Z\in\mathbb R$ and target $|t|\le\rho$ persist, with $v=1$. The first command is $p$. Translation of heights allows the first reply to be fixed at zero. Loss is the diameter of feasible terminal heights.

\begin{lemma}\label{game}
The minimax diameter is $K(p)=(1+X(p))^2$ with either full adaptation or commitment after two replies. For $X(p)<x<R$ all subsequent commands can be taken in $[-\rho,\rho]$ at diameter at most $Q$. With commitment after one reply and $\rho\le n$ the value is $(1+Y(p))^2$.
\end{lemma}
\begin{proof}
A radius-$x$ cover bounds the diameter by $Q$ using a command close to the lower state's target. With $p$ prescribed and $x<\rho/n$, the cover criterion is membership in some $F_j$, $0\le j<m$. Indeed $p$ must contribute, and the lengths on its left and right outside its cell must fit in $j$ and $n-j$ cells of length $2x$. Filling from the endpoints suffices. At $\rho/n$ ignore $p$. Conversely for $x<Y(p)\le1$ a hole at distance greater than $x$ from every command gives bands of width at least $Q$ at a single target (the width at distance $d>1$ is $4d$). Two heights separated by $Q$ can therefore share the whole record after translation. This proves the one-reply claim and covers the inner intervals.

\emph{Outer upper bound.} Reflect to $a\le p\le P(x)$ and take $b=-a$ second. After two replies let $V$ be a target attaining the greatest feasible height and let $d_b,d_p$ be the residuals above it. Compactness follows from the first band. Targets more than $Q$ lower must lie in
\[
 [-\rho,\rho]\cap[-a-1+\sqrt{Q+d_b},\ p+1-\sqrt{Q+d_p}].
\]
Indeed they must be farther than $x$ from both commands and cannot lie past either outer end. If the interval is longer than $2kx$, choose $z\pm kx$ strictly inside. Then $|z|<h$, $d=a+z,e=p-z>nx$. Squaring the endpoint inequalities and using $d_b\ge(|V+a|-1)_+^2$ and its counterpart gives
$-J(e)<V-z<J(d)$. This contradicts the endpoint test. Cover the interval by $k$ equal cells and query their centers, using arbitrary bounded commands if empty. No final pair can differ by more than $Q$.
At the cap $1/k<\rho/n$, a second command tending to positive infinity confines feasible targets to span $2+o(1)$. Indeed the first band bounds height differences and the squared distances at the second command differ by a bounded amount, so the actual distances differ by $o(1)$. Cover that hull by $k$ cells.

\emph{Lower bound.} Fix $0<x<X(p)$ and the second command $b$ that follows zero. We construct low targets of height zero and a high target $V$ of height $Q$. Subtract the first common reply $J_1$ from all heights and replies. This preserves the chosen $b$ and gives $|\sqrt{J_1}-|p||\le\rho+1$.

Use a low grid with spacing $2x$, span at most $2nx$, each point within two of $V$ and each distinct pair's midpoint within one of $V$. At any new command $y$ discard a nearest low. Each retained distance is the larger of the distances to that point and the discarded one, hence at least $x+(|y-V|-1)_+$ by the midpoint condition. Its upper band endpoint dominates the high lower endpoint. The reverse comparison follows from separation at most two: for low distance $d$ and high distance $d_V$ we have $(d-1)_+\le d_V+1$. Low bands intersect pairwise since their distance differences are at most $2kx<2$. Indeed only original extremes can be farther apart than $2kx$, and if both survive, $y$ lies at least $x$ inside both ends. Pairwise intersection of intervals supplies a common reply. These arguments persist on subsets until one low remains.

For $|p|<a$ take $m$ lows with $p$ midway in gap $i$. The possible ranges
\[
 [-\rho+(2i-1)x,\rho-(2(m-i)-1)x],\qquad 1\le i\le m-1,
\]
cover every such $p$ outside the inner intervals by comparing consecutive endpoints. With $V$ the grid center, $|p-V|\le kx<1$, low distances range from $x$ to at most $(2n-1)x$, and all first bands intersect. Pair midpoints deviate by at most $kx$ and $nx<2$. Start discarding at call two.

Otherwise reflect to $p\ge a$, $p>P(x)\ge(2n+1)x-\rho$. We retain $k+1$ lows through both calls. If $b\ge-a$, use $u+2ix$, $0\le i\le k$, and $V=u+nx$. Set $u=-\rho$ for $b+\rho\ge(2k+1)x$, and otherwise set
$u=b-(2j+1)x$ with $j=\lfloor(b+\rho-x)/(2x)\rfloor$. Then $-\rho\le u<-\rho+2x$, the grid fits and ends at least $x$ before $p$. At either command the nearest distance $w$ is at least $x$ and the high distance at most $w+(k-1)x$. Thus the high lower endpoint is at most $Q+(w-x)^2\le(1+w)^2$.

If $b<-a$, set $z=\min((p-a)/2,h)$, $d=z-b$, $e=p-z$. By the endpoint test and monotonicity both distances exceed $nx$ and the sum of $J$ values is positive. Use lows $z+(2i-k)x$, $0\le i\le k$, and choose
\[
 \max(-x,-J(e))<V-z<\min(x,J(d)).
\]
This is possible since $J(nx)>-x$. The inequalities put the high lower endpoint below the nearest low upper endpoint at both commands. In both constructions $V$ lies within $x$ of the grid center, so the separation and midpoint tests hold and low bands overlap. The last $k$ commands cannot eliminate all lows. Letting $x$ increase to $X(p)$ proves the lemma.
\end{proof}
\section{Which maxima can be recovered?}
Write $U=B(H)$ and $W(u)=\max_{B(\theta)=u}C(\theta)$, where $C=C_0$. Compactness and a subsequence of maximizing phases give upper semicontinuity. More generally let $W\ge0$ be upper semicontinuous on a known compact interval $U$ of length $T$, with maximum $M>0$ and maximizing set $A$. Our data are limiting curves
\[
 F_{m,\rho}^W(z)=\max_{u\in U}W(u)K_{m,\rho}(z-u).
\]
These are functions of a prescribed first command, distinct from individual calibration records. Theorem A concerns each fixed condition. We take families of limiting curves without interchanging a small-error limit and a supremum over conditions.

In the forward experiment the functions are known. In the inverse problem a separate observer sees the normalized risk profiles, with the same origin and scale across the models being compared. The observer knows $U$ but need not know how a location is parametrized by phase. No claim is made that a single sequence of calibration replies supplies a risk profile.

For any nonempty collection of conditions, the largest weight compatible with exact curves is
$W^\sharp(u)=\inf_{m,\rho,z} F_{m,\rho}^W(z)/K_{m,\rho}(z-u)$
over the observed indices. Indeed each admissible weight is bounded by these ratios and the infimum itself reproduces every curve by comparison with $W$. This is the usual adjunction \cite{hr,mar}. We ask when even the maximizing set can change within such a class.

\begin{thB}
Write $F=F_{3,2}^W$, $J=(U-1)\cup(U+1)$. If $T<4$, then
\[
 M=\tfrac14\max_J F,\qquad A=\{u\in U:F(u-1)=F(u+1)=4M\}.
\]
For every $T\ge4$ there are two continuous weights arising from $C^\infty$ response models with different maximizing sets and identical curves for all $m\ge3,\rho>0$ under full adaptation. At $T=4$ differentiability of the weight at the midpoint restores identification from $F$.
\end{thB}
\begin{proof}
At $(3,2)$ the central interval ends at $3x-2$ and the positive outer interval starts at $2-x$. Its right endpoint tends to infinity by Appendix A. Thus $X=1$ precisely at $\pm1$ among finite arguments. The peak set of $F$ is $(A-1)\cup(A+1)$. A false positive at $u$ requires both $u-2$ and $u+2$ in $A$. This proves the first claim.

In set notation, intersecting $U$ with the erosion of the peak set by $\{-1,1\}$ gives exactly $A\cup[U\cap(A-2)\cap(A+2)]$. Both shifted observation points are in $J$. Thus even at larger widths the test works whenever every pair of maxima four units apart has its midpoint in $A$.

At width four translate $U$ to $[-2,2]$. Only zero can be ambiguous. If it passes the two tests and belongs to $A$, differentiability gives $W(s)=M-o(s)$ as $s\downarrow0$, so $(4M-F(1+s))/s\to0$. If it passes but is absent, $2\in A$ and every maximizer at $1+s$ tends to 2 by upper semicontinuity. Indeed every cluster point must attain $4M$ at $z=1$, leaving only 0 and 2, and 0 was excluded. Near $-1$ on its right the central formula is $X(p)=(2+|p|)/3$. Thus $u=2$ is optimal for small positive $s$, giving $F(1+s)=M(2-s/3)^2$ and limit $4M/3$. The counterexamples follow from the construction in Theorem C.
\end{proof}

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{curves.pdf}
\caption{Left, the two finite peaks determine the shifts used for recovery. The tails approach four from below. Right, the smallest uniform error allowing a common record for two separated maximizing sets in Theorem C with $a=0.1$. The solid line uses $q=3,c_0=100$. For $q=1,c_0=0.05$ the dashed segment replaces the part above $0.01$, after which both curves coincide.}
\end{figure}

\section{Deterministic curve errors}
Suppose $|\widetilde F-F|\le\varepsilon$ on $J$. Estimate $A$ by the closure of the points in $U$ at which both shifted observations are at least $4M-\varepsilon$. If $M$ is unknown use $\sup_J\widetilde F-2\varepsilon$. Put $\eta=2\varepsilon/M$ in the first case and $4\varepsilon/M$ in the second. Define
\[
 r_\eta=2-\sqrt{4-\eta},\qquad
 \Delta(T)=4-\left(2-\frac{4-T}{6}\right)^2.
\]
For $T<4$ and $\eta<\min(0.0399,\Delta(T))$, every true maximum passes and each accepted point lies within $3r_\eta$ of $\{W\ge M(1-\eta/4)\}$. Under the margin assumption
\[
 M-W(v)\ge c_0\dist(v,A)^q,\qquad c_0>0,\quad q\ge1, \tag{G}
\]
this yields the Hausdorff bound
\[
 d_H(\widehat A,A)\le3r_\eta+(M\eta/(4c_0))^{1/q}.
\]
Here $d_H$ is the larger of the two directed worst distances to the other set.

Indeed both true shifted values at each accepted point are at least $M(4-\eta)$, including closure points by continuity. Each maximizing $v_\pm$ then has the stated weight and $X(u\pm1-v_\pm)\ge1-r_\eta$. For $|p|\le5$ and $0\le t<0.01$,
\[
 X(p)\ge1-t\ \Longrightarrow\ 1-3t\le |p|\le1+t.
\]
This follows by taking $x\uparrow1-t$ in the central and outer endpoints, since $P(0.99)>5$ by substitution. In fact $\sqrt{0.1608}-0.01<0.4$, so the tail formula of Appendix A gives $P(0.99)>1+1.99^2/0.8$. Our arguments lie within this compact range. Both maximizers cannot be within $3r_\eta$ of the respective outer alternatives $u\pm2$, since this would require $T\ge4-6r_\eta$. One must be within $3r_\eta$ of $u$. This proves the bound. Without a margin, $1-\delta u$ and $1-\delta(1-u)$ on $[0,1]$ have peaks a unit apart but all curves differ by at most $4\delta$ for $0<\delta<1$.

\subsection{Exact separation near width four}
Two mechanisms can hide a maximum. A second peak may enter from the edge of the interval, or a nearby location may carry nearly maximal weight. Write $a$ for a prescribed separation between maximizing sets. For $0\le b\le a$ define
\[
 H(t)=4-(2-t/3)^2,\qquad
 \Phi(b)=\min_{0\le t\le b}\{4-(2-t/3)^2[1-c_0(b-t)^q]\}.
\]
Thus $\Phi$ is positive for $b>0$ and nondecreasing: for a larger $b$ the loss increases on the old interval and on its extension it is at least the old endpoint loss. Write $\Delta(T)=H((4-T)/2)$.

\begin{thC}
Take $U=[-L,L]$, $T=2L\in[3.94,4]$, $M=1$ and impose (G). Assume only
\[
 0<a\le\tfrac12,\qquad q\ge1,\qquad 0<c_0a^q<1. \tag{S}
\]
Let $D_*$ be the sup norm of the difference of the $(3,2)$ curves on $J$ and $D_{\rm all}$ the supremum over $m\ge3,\rho>0,z\in\mathbb R$. Then
\[
 \min_{d_H(A_W,A_V)\ge a}D_*=
 \min_{d_H(A_W,A_V)\ge a}D_{\rm all}
 =\min\{\Delta(T),\Phi(a)\}=:\Lambda .
\]
The minima are attained by continuous weights induced by $C^\infty$ response models.
\end{thC}
\begin{proof}
Take a maximum $u$ of one weight at distance at least $a$ from the other maximizing set, interchanging weights if necessary. Reflect to have $u\ge0$. At $z=u+1$ the first curve is four. For the other, consider a location $v$ and put $y=1-X(z-v)$ at $(3,2)$. The kernel loss is $H(3y)$. If this is at least $\Delta(T)$ we are done with that term. Otherwise $0\le y<(4-T)/6\le0.01$. The localization above yields
\[
 1-3y\le |z-v|\le1+y.
\]
The negative sign would give $v\ge u+2-3y>L$. Hence $t=|v-u|\le3y$. If $t\ge a$ the loss is at least $H(a)\ge\Phi(a)$. Otherwise the other weight at $v$ is at most $1-c_0(a-t)^q$ by (G), and its product with the kernel is at most $4-\Phi(a)$. Maximizing proves the lower bound. At $T=4$ it is automatic.

For the opposite inequality put $t=|u|$, $\kappa=\max(2,c_0 a^{q-1})$ and
\[
 D(t)=c_0(a-t)_+^q,\qquad
 W_0(u)=1-D(t),\qquad W_1(u)=1-\min\{D(t),\kappa t\}.
\]
Then $A_0=[-L,-a]\cup[a,L]$ and $A_1=A_0\cup\{0\}$, at Hausdorff distance $a$. For $t\le a$ we have $D(t)\ge c_0(a-t)^q$ and $\kappa t\ge c_0t^q$. Thus both weights satisfy (G) and are strictly positive. Where the weight increases,
$W_1=1-\kappa t\le(1+t)^{-2}$ by convexity. The 1-Lipschitz radius gives
$1+X(p-u)\le(1+X(p))(1+t)$, so at every condition
\[
 F^1(p)=\max\{F^0(p),K(p)\}. \tag{H}
\]
The upper bound follows by domination of each modified term, and the reverse uses $W_1\ge W_0$ and $W_1(0)=1$.

Suppose the difference is positive. Put $x=\max_{v\in A_0}X(p-v)$. Then $0<x<X(p)\le R$, so $[p-L,p-a]$ and $[p+a,p+L]$ lie in different components of $E_x$ since $p$ is missing. Their lengths are $L-a\ge1.47>1$. Consecutive nonempty inner intervals and their neighboring outer intervals have positive gaps $2(\rho-nx)$ when all are present. For $\rho\le1$ every component has length at most $2\rho/n\le1$. Otherwise the two outer components are more than one apart since $2(\rho-x)>1$. As $2a\le1$, one interval must be in an inner component, of length $2(mx-\rho)<2x$. For $k\ge2$ we would have $2x<2/k\le1$, so only $m=3$ remains.

Reflect to make the left interval central. Then the right interval is in the positive outer component, and $p$ lies in the intervening gap. Hence
\[
 \rho-3x+L\le p<\rho-x,\qquad X(p)\le\min(1,\rho-p)\le\min(1,3x-L).
\]
Indeed if $y=\rho-p<R$ then $y>x$ and $3y>3x\ge\rho$, so the outer interval of $E_y$ starts at $p$. Otherwise the cap suffices. By (H) the increase is at most
\[
 (1+\min(1,3x-L))^2-(1+x)^2 .
\]
On $3x-L>x$ this increases up to $x=(1+L)/3$ and decreases thereafter, giving $\Delta(T)$. At $T=4$ the required strict inequality would force $x>1$, which is impossible. 
For the second bound keep the same reflection and put $b=X(p)$. We have $p\ge L+\rho-3x>L-x\ge0.97$ since $2x<\rho$. For $0\le t\le a$ the argument $p-t$ is positive and
\[
 X(p-t)\ge\min\{R,(\rho+p-t)/3,\rho-p+t\}\ge b-t/3 .
\]
Indeed membership in the central or positive outer interval requires the corresponding radius in the first minimum. Moreover $b\le(\rho+p)/3$ by the central interval (or the cap), and $b\le\rho-p$ as above. Hence by using location $t$ in the first weight the increase is at most
\[
 (1+b)^2-[1-c_0(a-t)^q](1+b-t/3)^2
 \le 4-[1-c_0(a-t)^q](2-t/3)^2 .
\]
The last inequality uses monotonicity in $b\le1$. Minimize over $t$. This gives both upper bounds for the same pair and finishes the proof.
\end{proof}

\paragraph{Evaluating the crossover.}
The width term is exact precisely when $\Delta(T)\le\Phi(a)$. The stronger sufficient test
$(4-T)/2+(\Delta(T)/(4c_0))^{1/q}\le a$
follows by splitting at $t=(4-T)/2$ and bounding either the kernel loss or four times the weight deficit. In particular it holds for $a=0.1,c_0=100,q=3$ throughout the window. By contrast for $a=0.1,c_0=0.01,q=1$ one has $\Phi(a)=0.004$, below $\Delta(3.94)=0.0399$.

For computation the log of the product in $\Phi(a)$ is strictly concave on $[0,a]$ (the log of the positive concave weight is concave). Its derivative has the sign of
\[
 c_0 q(a-t)^{q-1}(6-t)-2[1-c_0(a-t)^q].
\]
Thus one uses an endpoint or a unique interior zero. For $q=1$ use the one-sided value at $a$. We do not claim optimality of the width window.

\subsection{Smooth realization and the boundary}
At width four the pair in Theorem C proves the nonidentifiability assertion in Theorem B. For larger widths extend both weights by one on the added intervals. This adds identical terms to the two maxima. It remains to verify the smooth realization, since a corner in a weight as a function of location need not imply one in the physical response.

Let $H=[0,1]$. Partition $[-L,L]$ at $0,\pm a$ and the two signed solutions of $D(t)=\kappa t$ for $0<t<a$. There is one positive solution by strict monotonicity. Map consecutive equal subintervals of $H$ onto these pieces by affine rescaling of
\[
 \psi(s)=\frac{\exp(-1/s)}{\exp(-1/s)+\exp(-1/(1-s))},\qquad 0<s<1,
\]
with endpoint values zero and one. The resulting $B$ is strictly increasing, with all positive-order derivatives zero at the joins. Extend constantly past $H$. The two compositions $W_i\circ B$ are $C^\infty$. Indeed each branch is smooth in the interior. At a corner the one-sided differences from the common endpoint value vanish to all orders. At $t=a$ even a nonintegral power of the vanishing factor is a smooth positive factor times an exponential $\exp(-q/s)$ in the rescaled distance $s$ to the join. Its derivatives vanish there. This verifies the claim without differentiating an inverse at a zero of $B'$.

Choose $0<\epsilon<0.01$ so that $16c_0a^q(1/4+\epsilon)^2<1$, possible by (S). On $I=[-\epsilon,0.35]$ set $f(s)=s^2$ and
\begin{align*}
 A_i(\theta)&=24+16\int_0^\theta(W_i(B(v))-1)\,dv,\\
 g_{r,i}(s,\theta)&=\theta+A_i(\theta)(s-1/4-rB(\theta))^2.
\end{align*}
Then $8<A_i\le24$, $G_r(\theta)=\theta$, and at $r=0$ the phase derivative is bounded below by $1-16c_0a^q(1/4+\epsilon)^2>0$. This persists for small $r$ by uniform convergence. The input secants $s+y$ and $A_i(s+y-2b_r)$ cannot simultaneously approach zero since $b_r=1/4+rB$ stays uniformly positive. Fixed anchors on both sides are available. At the fold the limiting conversion factor is
\[
 \frac{(1+A_i'/16)A_i}{2(A_i/2)}=1+A_i'/16=W_i(B(\theta)).
\]
The fibers of $B$ on $H$ are singletons. These models satisfy the strengthened assumptions after Theorem A and finish both realizations.

\paragraph{Identification without uniform stability.}
At $T=4$ impose midpoint differentiability and take $q>1$ in (S). Theorem B gives identification, yet the infimum of $D_{\rm all}$ for sets at distance at least $a$ is zero and is not attained. For this paragraph alone replace $D(t)$ by $c_0a^q(1-t^2/a^2)_+^q$. This makes $W_0$ differentiable at zero, preserves (G) since $a-t^2/a\ge a-t$ on $[0,a]$, and leaves (H) and the width bound unchanged. In $W_1$ replace $\kappa t$ on $[0,\delta]$, $0<\delta<a$, by $\kappa t^q/\delta^{q-1}$. The result is differentiable at zero with derivative zero, retains the same maxima and satisfies (G) since $\kappa/\delta^{q-1}\ge c_0$. The change is at most $\kappa\delta$, hence all curves change by at most $4\kappa\delta$. The preceding construction applies after adding the new joins to the partition and using a common parametrization for both weights. Smoothness is asserted for each model separately. No common derivative bound across this approximating sequence is assumed.

\paragraph{Uniform control at the midpoint.}
At $T=4$ suppose every weight satisfies, for some slope $d$ depending on the weight,
\[
 |W(v)-W(0)-dv|\le B|v|^{1+\alpha}\quad (|v|\le h),
\]
with common $B,h,\alpha>0$. For $0<s<\min(h/2,a/4,0.03)$ every pair separated by at least $a$ satisfies
\[
 D_*\ge \min\{H(s),\Phi(a/2)\}-16B(2s)^{1+\alpha}.
\]
The right side is positive for sufficiently small fixed $s$. To see this, take $u\ge0$ as in the lower bound. If $u\ge s$ use $w=u$. Otherwise use $w=2s$. Extrapolate from $-2s$ through $u$ to $2s$. For the affine approximation $l$ we have $l(-2s)\le1+E$ and $l(u)\ge1-E$, where $E=B(2s)^{1+\alpha}$. Since $(2s-u)/(2s+u)\le1$, we have $l(2s)\ge1-3E$ and $W(2s)\ge1-4E$.
At $z=w+1$ the competing curve loses at least $\min\{H(s),\Phi(a/2)\}$: the previous localization applies with $3y<s$, as $w+2-3y>2$ and $w$ is at least $a/2$ from the competing maxima. The first curve loses at most $16E$, proving the bound. This is a sufficient quantitative restriction, with no optimality assertion.

\paragraph{Interpretation.}
For the class in Theorem C the pointwise midpoint of the two curve families lies within $\Lambda/2$ of each. Below this error the triangle inequality precludes two compatible maximizing sets separated by $a$. At or above the threshold every estimator incurs Hausdorff error at least $a/2$ on one member of the pair. The converse for estimation at $a/2$ does not follow from pairwise separation alone. These constants concern deterministic error on limiting curves. Estimating such curves from raw data is a separate problem.

\paragraph{A finite-error consequence.}
Compare two models satisfying the strengthened assumptions after Theorem A, in the coordinates just specified, at $(m,\rho)=(3,2)$. Write $R_{i,r}(z)=M^{(i)}_{r,j}(d_{i,r}+rz)/r^2$ for $i=1,2$. On the compact set $J$ these commands are eventually admissible. If $\|R_{i,r}-F_i\|_{\infty,J}\le E_i(r)$, then
\[
 d_H(A_1,A_2)\ge a\quad\Longrightarrow\quad
 \|R_{1,r}-R_{2,r}\|_{\infty,J}\ge \Lambda-E_1(r)-E_2(r)
\]
under Theorem C. This is the triangle inequality. For a fixed pair the remainders are $O(r)$, so a common observation with error $\varepsilon$ rules out separation by $a$ if $2\varepsilon+E_1(r)+E_2(r)<\Lambda$. A class-wide assertion requires common bounds. We neither take a uniform limit over all conditions nor assert that the finite-error bound is sharp.

\appendix
\section{Proof of the uniform law}
\begin{lemma} For $3/4\le\lambda\le5/4$,
\[
 |X(p/\lambda)-X(p)|\le L_{m,\rho}|\lambda-1| \quad(p\in\mathbb R). \tag{2}
\]
\end{lemma}
\begin{proof}
Section 3 gives the Lipschitz bounds. $Y$ is 1-Lipschitz and constant off a bounded interval, so (2) holds for $Y$ as well. For $X$, the only case in which the sublevel endpoints can be unbounded as $x\uparrow R$ is $k=1,\rho=2$. Indeed in the second branch of Section 3 the possibly small denominator is $2-kx+J_x(2\rho-nx)$, bounded below by $3-(2k+1)x$ since $J_x(nx)=1-nx$. For $k\ge2$ its limit inferior is at least $1-1/k$. For $k=1,\rho<2$ the bound stays positive, and for $\rho>2$ strict increase of $J$ gives a positive limit even at $x=1$. In these cases $X$ is constant in the tails, which proves (2).

For the remaining case write $u=1-x$ and $h=\sqrt{16u+8u^2}-u$. Direct substitution in the outer endpoint of Section 3 gives, for sufficiently small $u>0$,
\[
 P(1-u)=1+\tfrac12(h+(2-u)^2/h)
 =\frac1{2\sqrt u}+\frac98+O(\sqrt u).
\]
As a function of $\sqrt u$ the expression has a convergent Laurent series near zero. Differentiation gives $P'(1-u)=1/(4u^{3/2})+O(u^{-1/2})$. Hence on the positive tail the inverse satisfies $pX'(p)=O(p^{-2})$ and
\[
 4-K(p)=p^{-2}+O(|p|^{-3}).
\]
Integrate the bounded logarithmic derivative of $X$ (meaning the derivative of $X(e^t)$ with respect to $t$) on the tail and use ordinary Lipschitz continuity on the remaining compact set. This proves (2), including the negative tail by reflection. In particular dividing a coordinate of order $1/r$ by $1+O(\eta_r)$ costs $O(\eta_r)$ in $X$.
\end{proof}

\subsection{A chart with a frozen horizontal origin}

Fix a phase $\theta_0$, write $b_0^*=b_r(\theta_0)$, $P=(a-b_0^*)/r$, and keep this $P$ throughout the argument. For a reference phase $\nu$ with $|\nu-\theta_0|\le Lr$, consider states $|\theta-\nu|\le Dr^2$. Here $L$ and $D$ are fixed before the error inflation. Use $Z=(G(\theta)-G(\nu))/(\gamma(\nu)r^2)$ and $t=-w/r$. Here $P$ is computed separately for each command from the same frozen origin. The transformation of each reply is defined with a cutoff $P_c>\rho+5$ based only on the frozen $P$.

For $|P|\le P_c$ take $(Y-G(\nu))/(\gamma(\nu)r^2)$. Outside the cutoff take $\Phi_{a,\nu}(Y)/(\gamma(\nu)r^2)$ where on the side of the minimum containing $a$,
\[
 \Phi_{a,\nu}(g_r(y,\nu))=\gamma(\nu)(y-b_r(\nu))^2 .
\]
Extend linearly from both ends of this branch using its endpoint slopes. At the minimum the slope is 1. Denote either normalized map by $T_{a,\nu}$. The side is constant in this phase window, since $|b_r(\nu)-b_0^*|/r\le L\|b'_r\|_\infty=o(1)$. In particular $T_{a,\nu}(Y)$ is continuous in $\nu$ at fixed $Y$. For the far map the inverse branch is continuous up to its endpoints by strict monotonicity and compactness, with endpoint slopes continuous in $\nu$. The cutoff does not change when changing $\nu$.

There exist uniform $0<d_1\le d_2$ such that every response map has slopes between $d_1/r^2$ and $d_2/r^2$. This follows by bounding $|g_s(y,\nu)|/|y-b_r(\nu)|$ above and below using compactness and the nondegenerate minimum. With $s=A\eta_r\le1/4$ and $\lambda_\pm=1\pm s$, for sufficiently large fixed $A$ the transformed feasible interval
$\mathcal B=T_{a,\nu}(\{g_r(a-rt+e,\theta): |e|\le r\})$ for $|t|\le c/r$ satisfies
\[
 Z+s/2+B_{\lambda_-}(P,t)\subseteq\mathcal B
 \subseteq Z-s/2+B_{\lambda_+}(P,t),\qquad
 \rho\lambda_-\le c/r\le\rho\lambda_+. \tag{3}
\]

To verify this, first use $P_\nu=(a-b_r(\nu))/r$. In the near chart Taylor expansion at the minimum costs $O(\omega(r))$ in the normalized response, and the change of $g(y,\theta)-G(\theta)$ with phase costs $O(r)$ since its phase derivative is bounded by a constant times $|y-b_r(\theta)|$. In the far chart the subtraction of the height is exact at $\nu$ in squared coordinates. The derivative of $\Phi$ differs from one by at most a constant times $\omega(l)$ at input distance $l$. Throughout the vertical perturbation of size $O(Dr^2)$ the corresponding clipped distance is at most $C_D r(1+|P|)$ by quadratic growth. By subdividing line segments in the rectangle,
$\omega(C_Dr(1+|P|))\le(1+C_D(1+|P|))\omega(r)$.
More explicitly, for $y=a-rt+e$ the change in raw response is $G(\theta)-G(\nu)+O_D(r^3(1+|P|))$ by integrating the mixed derivative bound. The derivative error of $\Phi$ multiplies a total raw change $O_D(r^2)$. After division by $\gamma(\nu)r^2$ these estimates hold pointwise for every $e$, hence also for the minimum and maximum over $e$. This gives endpoint error $O_D((r+\omega(r))(1+|P|))$. Replacing $P_\nu$ by $P$ adds $O_L(\|b'_r\|_\infty(1+|P|))$ by the difference of squares. The endpoint slack on each side of (3) is at least $s(1+|P-t|)/6$ by direct subtraction. Indeed, for $d=|P-t|$ the lower squared endpoint gains at least $s/2+s(d-5/4)_+$ in the required direction including the shift, and the upper endpoint gains at least $s(5/4+2d)$, and $|t|\le\rho+1$. Increase $A$ to absorb these errors and the radius ratio. The constants of this comparison are independent of $a$.

For phases in the $Dr^2$ window a stationary-value gap $\gamma(\nu)r^2 q$, with $q$ bounded, gives an equal-sample pair with half-gap
\[
 r^2\big(C_r(\theta_0)+O_{L,D}(\eta_r)\big)q. \tag{4}
\]
Every equal-sample pair has the same estimate. Here an equal-sample pair means two explanations with identical readings of both sample channels. For distinct phases their inputs must differ and straddle $s_0$ by strict monotonicity. Separation bounds their distance by $\|g_\theta\|_\infty|\theta_1-\theta_2|/\ell$, hence both are within $O_D(r^2)$ of the fold. Conversely move the two inverse branches of $f$ continuously apart from the fold at a common level. At fixed phase their response difference has constant sign and magnitude at least $\ell$ times their separation. Assign the phases so this sign opposes the phase difference at coincidence. At separation $2\|g_\theta\|_\infty|\theta_1-\theta_2|/\ell$ it dominates, so a crossing exists. For equal phases take identical inputs. For a nonzero gap the mean value theorem in the input, phase and stationary value gives half the input separation as
\[
 r^2q\frac{\gamma(\nu)|g_\theta(\xi,\theta')|}
 {2|g_s(\xi',\theta'')|\,|G'(\theta_*)|},
\]
with intermediate arguments in these neighborhoods. At the fold all first derivatives vary by $O(r)$ between the two windows. The curvature difference is $O_L(\omega(r))$. Uniform separation and the sole stationary point of $f$ are used here.

\subsection{Lower comparison with the first reply fixed}

Fix any physical policy with initial command $a_1$. Take a maximizing phase in (1) and move it to $\theta_0$ at least $(L+1)r$ inside $H$. The cost in the argument of $X$ is at most $(L+1)\|b'_r\|_\infty$ and in $C_r$ is $O_L(\eta_r)$. Respond with $Y_1=g_r(a_1,\theta_0)$. The physical second command is now fixed. Use the frozen ideal coordinates $p_i=(a_i-b_0^*)/(\lambda_-r)$.

For $0<x<X(p_1)$ take the unshifted ideal witness of Lemma 1 against $p_1,p_2$. The crucial step is to find $\nu$ in the allowed window for which
\[
 T_{a_1,\nu}(Y_1)=\lambda_-^2J_1+s/2. \tag{5}
\]
Write $P=P_1$. The right side differs from $P^2$ by at most $H_0(1+|P|)$, with a constant depending only on $\rho$, since $|\sqrt{J_1}-|p_1||\le\rho+1$. For the response at phase $\nu$ itself,
\[
 T_{a_1,\nu}(g_r(a_1,\nu))=P^2+o_L(1)(1+|P|)
\]
uniformly. This follows directly from the two charts, with the near-chart Taylor remainder and the frozen-origin displacement. At $\nu=\theta_0\pm Lr$ the change from this value to $T_{a_1,\nu}(Y_1)$ has opposite signs at the two ends and magnitude at least $d_1\beta L/r$. Since $|P|\le |I|/r$, choose $L$ such that $d_1\beta L>(H_0+1)(1+|I|)$, then take $r$ sufficiently small. For example $H_0=(\rho+2)^2+2(\rho+1)$ suffices by factoring the difference of squares. Continuity gives (5). The reference phase may depend on $x$ and the second command. Only the scalar first reply is supplied to the policy, and all these choices give that very same reply. In particular the choice of $L$ does not depend on the actual second command or the inflation constant.

Take the low phase to be $\nu$ and the high phase to have stationary value $G(\nu)+\gamma(\nu)r^2\lambda_-^2 Q$. Choose $D$ large enough for this gap, using $Q\le4$, before choosing $A$. For an ideal target $t$ use the same physical bias $-\lambda_-rt$ throughout. From the second call onward return the inverse transform of $\lambda_-^2J_i+s/2$ at each successive unshifted ideal reply. The left inclusion of (3) preserves both phases and all surviving targets, including the first call by (5). Choice of $\nu$ after $a_2$ cannot alter $a_2$ because $Y_1$ is unchanged. No continuity of the design is used. Equation (4) gives the lower bound on taking $x$ up to $X(p_1)$. Lemma 2 removes the dilation, and ordinary Lipschitz continuity removes the initial inward displacement. For commitment after one reply the whole command list is fixed at $Y_1$ and the hole witness of Lemma 1 is used in exactly the same chart.

\subsection{Upper comparison with a delayed choice of reference}

After the first physical reply choose any consistent $\theta_0$. The entire consistent phase set is within $Lr$ of this phase by the $O(r)$ input uncertainty and nonvanishing phase derivative. Use the frozen ideal coordinate $p_1=P_1/\lambda_+$. For $X(p_1)<R$ choose the bounded ideal second command from Lemma 1 with radius at most $X(p_1)+r$ and below $R$. Implement coordinate $p$ by $b_0^*+\lambda_+rp$. When $X(p_1)=R=\rho/n$, use the $n$ equal-cell centers. All these second commands are within $O(r)$ of every consistent minimum. Their common response restricts all currently consistent phases to a $Dr^2$ window by quadratic growth and the positive lower bound on $|G'|$. This $D$ can be set in advance using $\lambda_+\le5/4$ and $L\|b'_r\|_\infty\le1$.

Choose $\nu$ in the twice-consistent set. Transform \textbf{both} recorded replies now, divide by $\lambda_+^2$, and subtract the first of these values. The ideal first reply is zero. The second coordinate was chosen solely from $p_1$ and that zero, so it is still correct. Explicitly, with $U_i=T_{a_i,\nu}(Y_i)/\lambda_+^2$, the right inclusion of (3) gives
\[
 U_i-U_1\in \frac{Z-s/2}{\lambda_+^2}-U_1+
 B_1(P_i/\lambda_+,t/\lambda_+).
\]
The target and the shifted height of each state are unchanged across calls. The height diameter rescales by $\lambda_+^2=1+O(\eta_r)$. Choose the remaining bounded commands as its batch, keeping $\nu$ fixed. Apply (4) and use the midpoint of the extreme feasible samples. By (2) this gives the required upper bound. For commitment after one reply, use the prescribed-point cover and transform the record retrospectively for analysis only. The remaining cover centers may be projected into $[-\rho,\rho]$, so a bounded second command is available.

There remains $X(p_1)=R=1/k<\rho/n$. If $|P_1|\le P_c$, the first call already gives an $O(r^2)$ phase window. A fixed anchor as second call bounds the span of the consistent physical biases by $2r+O(r^2)$ using its nonzero slope. If $|P_1|>P_c$, choose a fixed anchor on the opposite side of the minimum. Then the span of consistent biases is at most $2r$ exactly. Indeed a larger separation orders the two actual inputs strictly in the same direction in both calls. For every consistent phase both input intervals remain on their respective sides of the minimum. The signs of the two changes in response at fixed phase are opposite, while changing phase has the same sign in both calls. They cannot both cancel.

Cover the hull of $-w/r$ by $k$ equal cells about the frozen origin. The true normalized minimum can differ from the frozen one by $O_L(\|b'_r\|_\infty)$. The first of these $k$ bounded calls gives an $O(r^2)$ phase window, and the nearest call to the lower target bounds the normalized height gap by $(1+1/k)^2+O(\eta_r)$ by Taylor expansion. This includes $k=1$. Equation (4) finishes the cap case. All branches commit by the second reply. This proves (1). \hfill$\square$
\subsection{Sharp dependence on the speed of the minimum}\label{speed}
The term $\|b'_r\|_\infty$ in (1) can control the entire remainder even when the actual functions $C_r,b_r$ are used. We prove this directly in a family that also allows a nonconstant limiting minimum. Fix
\[
 I=[-1/2,2/5],\quad H=[0,1/20],\quad f(s)=s^2,\quad
 g(s,\theta)=\theta+(s-b(\theta))^2,\qquad b(\theta)=1/5+\delta\theta .
\]
Let $m=3$, $a=-3/10$ be prescribed, $c=\rho r$, $1\le\rho\le2$, $0\le\delta\le1$, $0<r\le10^{-4}$. The phase derivative is at least $3/5$ and the two input secants differ by $2b\ge2/5$. Define
\[
 C_*=\tfrac54+\delta/2,\quad B=\frac{\rho-1}{1+\delta},\quad
 x_*=\frac{1+B}{2},\quad
 h=1-16r,\quad B_-=(B-24r)_+,\quad x_-=(h+B_-)/2.
\]
\begin{lemma}\label{driftlemma}
For full adaptation, commitment after two replies, and even commitment after one reply, the following bounds hold simultaneously:
\[
 (C_*-44r)(1+x_-)^2\le \frac{M_{r,j}(a)}{r^2}
 \le C_*(1+x_*+12r)^2. \tag{6}
\]
\end{lemma}
\begin{proof}
Fix a possible first reply $Y$ and solve $g(a,\tau)=Y$, extending the polynomial to $[-8r,1/20+8r]$ for this calculation. At the true phase the displacement changes the reading by at most $3r\cdot1.11$, and the phase derivative at $a$ is at least one on the extension. Thus $\tau$ exists uniquely. Write $D=b(\tau)-a$ and use coordinates centered at $b(\tau)$ with unit $r$. In an explanation with phase $\theta$, put
\[
 v=-w/r,\quad e=-e_1/r,\quad u=v+\delta(\theta-\tau)/r,\quad l=u+e .
\]
Then a later command $p$ returns a value in $\theta+r^2 B_1(p,u)$. The first reply gives the exact relations
\[
 \tau+D^2=\theta+(D+rl)^2,\qquad
 v=u+\kappa l,\qquad \kappa=\delta(2D+rl).
\]
Both $D$ and $D+rl=b(\theta)-a+r(v+e)$ are positive. Thus $(1+\kappa)l=v+e$ implies $|l|\le3$, and $\kappa\ge\delta-19r$ since $D\ge1/2-8r$. Consequently
\[
 |u|=\frac{|v-\kappa e|}{1+\kappa}
 \le1+\frac{\rho-1}{1+\kappa}\le1+B+24r.
\]
Therefore two commands at $\pm(x_*+12r)$ cover the targets with radius $x_*+12r$. Both are admissible in physical coordinates. The command covering the lower phase bounds any feasible phase gap by $r^2(1+x_*+12r)^2$. Equal sample readings at distinct phases force opposite inputs, with exact half-gap per unit phase gap
\[
 \frac{1}{2(b(\theta_1)+b(\theta_2))}+\frac{\delta}{2}.
\]
This follows by subtraction and is at most $C_*$. The midpoint estimator gives the upper bound.

For the lower bound return $Y=g(a,4r)$ before seeing the second command $p$ in these coordinates. Now $\tau=4r$. For every center $|l|\le B_-$ define the lower phase
\[
 \theta=Y-(D+rl)^2,\qquad 2r\le\theta\le6r.
\]
All targets $|u-l|\le h$ can share the first reply at either phase $\theta$ or $\theta+r^2Q$, where $Q=(1+x_-)^2$. For the lower phase set $v=u+\kappa l$. Since $\kappa\le\delta+9r$, we have $(1+\kappa)|l|\le\rho-1$ by the definition of $B_-$. Thus $|v|\le\rho-16r$. At the higher phase reduce $v$ by $\delta rQ$ to keep $u$ unchanged. Both shared biases are admissible.

For either phase $\theta'$ the actual first band is exactly
\[
 [\theta'+(D+r(u-1))^2,\ \theta'+(D+r(u+1))^2].
\]
The point $l$ is at least $16r$ inside $[u-1,u+1]$. The derivative of $(D+rt)^2$ there is at least $0.99r$. Hence the lower-phase band contains $Y$ with margin at least $15r^2$ on each side, sufficient for the upward shift $r^2Q\le4r^2$. Each explanation keeps its own $v$ fixed thereafter.

Write $x=x_-$, so $x\le h$ since $B_-\le h$. Reflect the normalized target intervals and later commands if needed to assume $p\ge0$. For $p\le x$ choose $l=\min(p,B_-)$ and two low targets $p\pm x$, which fit since $2x=h+B_-$. For $p>x$ choose $l=-B_-$ and lows $-2x,0$. In either case the lows are $2x$ apart and their nearest distance $w_0$ from $p$ is at least $x$. Put the high target at the nearer low. All three second bands intersect. The low bands intersect by spacing, and the high lower endpoint relative to the low height in squared units is
$Q+(w_0-1)_+^2\le(1+w_0)^2$,
since the unit band width is nondecreasing and equals $Q$ at $x$. The reverse comparisons follow from separation at most two.

After any third command discard the nearer low. The farther distance is $x$ plus the distance to the midpoint, hence at least $x+(d-1)_+$ for high distance $d$, since the high target is within one of the midpoint. As in Lemma~1 a common third reply remains. The exact opposite-input solution exists inside $I$ because its magnitude is at most $4C_*r^2$. Both phases are at most $7r$, so the half-gap factor is at least $1/(0.8+28r)+\delta/2\ge C_*-44r$. This proves (6).
\end{proof}

\paragraph{Two consequences.}
For fixed $\rho$ the expression on the right inside the absolute difference in (1) is $C_*(1+\rho/2)^2+O(r^2)$, since all first positions are at least $1/(2r)$ in magnitude and the only nonconstant tail is covered by (2) and its proof. The one-reply expression has the same leading term. Subtracting the actual normalized minimax risk gives, as $\delta\to0$,
\[
 \tfrac54(1+\rho/2)(\rho-1)\delta+O(\delta^2+r).
\]
For $\rho=9/5$ and $\delta=\sqrt r$, this is $1.9\sqrt r+O(r)$. All the assumptions of Theorem A hold and $\omega=0$, so removing the speed term while retaining the other terms would fail. For $\delta=1$ at the same ratio, the prediction would tend to $6.3175$ but (6) gives $5.0575$. Here the limiting minimum varies with phase. This rules out simply dropping the constant-limit hypothesis. The example concerns a prescribed distant first command, with no assertion about the freely optimized risk.
\section{Three quantitative consequences}
\subsection{Selecting finitely many locations}
Let $\rho\le1$, $0\le T\le2R$ and $W=1$ on $[0,T]$. The best lower approximation obtained by retaining at most $N$ locations is described by
\[
 \sup_{\substack{S\subset[0,T]\\1\le |S|\le N}}\inf_z\max_{u\in S}X(z-u)
 =x_N=\min\left(\frac{\rho+T/2}{m},\frac{\rho N}{nN+1}\right).
\]
In particular at $T=2R$ no finite subset preserves the optimized value. This count measures retained locations, independently of the number of calls.

For $\rho/m\le x<R$, the sublevel set has $m$ intervals of length $l=2(mx-\rho)$ separated by gaps $g=2(\rho-nx)$. Fitting $S$ by translation is equivalent by symmetry to achieving radius $x$. The first bound comes from one interval, or the cap. For $N=1$ the result follows at once. For $N\ge2$ take $N$ equally spaced points spanning $l$ at $x=x_N$, using one point if $l=0$. Then $l\le T$ and $l/(N-1)\le g$. At smaller radii the gaps are too large to cross and one component is too short.

For the second upper bound take $x=\rho N/(nN+1)$, so $l=(N-1)g$ and $2R=l+(1+1/n)g$. Translate the leftmost point to zero and denote the span by $D$. If $D>l$, put $b=D-l<2g$. An adjacent pair $v,w$ with $w-v\ge g$, $v\le l$, $w\ge b$ permits a split across two intervals by placing the first right endpoint in $[v,l]\cap[b-g,w-g]$. This intersection is nonempty since $b-g\le l$. Without such a pair each spacing at least $g$ lies entirely in $[0,b)$ or $(l,D]$, at most one per side. Then $D\le(N-1)g+2(b-g)_+<D$, a contradiction.

\subsection{When one location dominates another}
Put $d_*=\sqrt{22}/2-2$ and $b=\sqrt{d^2+4d-1/2}-d$ in the middle branch below. The largest factor ensuring that a weight at most this fraction of another can be dropped when the separation is at most $d$ is, for pairwise comparison,
\[
 \inf_{m,\rho,\,|p-q|\le d}\frac{K(p)}{K(q)}
 =\begin{cases}
 ((1+2d)/(1+3d))^2&0\le d\le1/4,\\
 ((1+b)/(1+b+d))^2&1/4<d<d_*,\\
 (8-\sqrt{22})^2/16&d\ge d_* .
 \end{cases}
\]
Indeed with $\alpha=\inf X$, the square root of the ratio is at least
$(1+\alpha)/(1+\alpha+\min(d,R-\alpha))$ by Lipschitz continuity. For $k\ge2$, $\alpha\ge2R/3$ since $x<2R/3$ implies $nx<1$ and $mx<\rho$, leaving $E_x$ empty. For $m=3,\rho\le3/2$ we have $\alpha=\rho/3$. In both cases $R-\alpha\le\alpha/2$, yielding the first branch as a lower bound by splitting at $\alpha=2d$. For $d\ge1/4$ the respective square root bounds are at least $8/9$ and $6/7$ since $R\le1/2$ and $R\le3/4$, respectively.

For $m=3,\rho>3/2$ the first outer interval appears at $D=a$, giving $\rho=f_*(\alpha)=\alpha+(1+4\alpha)/(4-2\alpha)$ until $\alpha$ reaches one, after which it stays there. Thus $\alpha\ge1/2$, sufficient for the first branch. Up to $\rho=2$, $R-\alpha=f_*(\alpha)/2-\alpha$ increases from $1/4$ to $d_*$. The bound decreases while $R-\alpha\le d$ since $2+f_*-(1+\alpha)f_*'$ is negative at $1/2$ and decreasing. It increases thereafter, and is nondecreasing for $\rho\ge2$ where $R=1$. Solving $R-\alpha=d$ gives the middle branch. Equality for $d>0$ uses $m=3$ and respectively $\rho=6d,2(b+d),2$ with $p=\rho-\alpha$, $q=\rho/2$. The latter point lies between the central and outer intervals for every $x<R$, so $X(q)=R$.

\subsection{A finite-radius budget}
For $(m,\rho)=(3,2)$, $c=2r$, take $I=[-1,1]$, $H=[0,1]$, $f(s)=s^2$,
$g_r=\theta+(s-1/4-rT\theta)^2$, $0\le T\le4$, $r\le10^{-3}$. Here $U=[0,T]$ and $W=1$. At $a=1/4+rz$, $z\in J$, the error of $M_{r,j}(a)/r^2$ relative to $F(z)$ for the two policies in Theorem A is at most
\[
 E=\frac{25}{4}\frac92 Tr+36\sigma,\qquad \sigma=64Tr^2 .
\]
Indeed $|z-T\theta|\le5$ so the first reply confines phases to span $64r^2$. Relative to a consistent phase the scaled center therefore moves by at most $\sigma$. In the squared model the inclusions (3) follow directly with radii $1\pm\sigma$ and no vertical shifts, by inclusion of input intervals. For the lower comparison move a maximizing phase inward by at most $64r^2$, return its stationary value, and normalize to first reply zero. For $\lambda=1-\sigma$ every ideal height $Z'$ then satisfies $-64\le\lambda^2 Z'\le0$ by the first band. The corresponding phases stay in the allowed window. For the upper comparison use $\lambda=1+\sigma$ and the bounded cover or game construction of Lemma 1.

For opposite samples the exact half-gap divided by the phase gap is $1/(2(b_1+b_2))+rT/2$, where $b_i=1/4+rT\theta_i$, differing from one by at most $(9/2)Tr$. This follows by equating the two squared responses at opposite inputs and gives admissible samples for the stated phase gaps. If $q$ is the original scaled position and $P$ the reference position, then $|P-q|\le\sigma$ and $|q|\le5$. Hence $|\lambda(1+X(P/\lambda))-(1+X(q))|\le8\sigma$. The sum of these factors is at most $9/2$ and their squares at most $25/4$, proving the budget.

In general $F$ is $4M$-Lipschitz. A grid with covering radius $h$ and observation error $\varepsilon_0$ on normalized risks gives total error $E+\varepsilon_0+4Mh$ by nearest-point interpolation whenever a valid uniform remainder $E$ is available. The explicit budget above is specific to constant weight.

\paragraph{AI assistance and verification.}
ChatGPT generated the manuscript, mathematical arguments and computational checks with human direction. The calculations are supplementary tests. Independent verification is pending.

\end{document}